\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Optimal discrimination of near-coplanar spin triads without a shared frame},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Optimal discrimination of near-coplanar spin triads without a shared frame}
\ifdefined\AnonymousReview
  \author{Anonymous}
  \hypersetup{pdfauthor={}}
\else
  \author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
    \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
    \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
  \hypersetup{pdfauthor={Lin Tao}}
\fi
\date{}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
We compare optimal rotationally invariant binary discrimination under equal priors with measurement of scalar spin chirality for an ordered product of three spin-$j$ coherent states. The hypotheses differ only by the sign of a tilt $h/\sqrt{j}$ out of the plane defined by the first two spins. For fixed $h>0$, the full Haar-twirled Helstrom error converges to that for a single pair of oppositely displaced thermal oscillator states. The scalar triple product, even with arbitrary processing of its entire finite-spin spectrum, has limiting error $\Phi(-h)$, strictly larger than the optimal limit. A weak-operator converse covers all invariant measurements, while exact finite-spin scalar operators implement the oscillator lower bound. A two-dimensional rotation of the momentum test gives an explicit positive lower bound on the limiting error gap. These hypotheses concern labelled spin directions, not spatial parity.
\end{abstract}

\section*{Experiment and main
result}\label{experiment-and-main-result}

A receiver is given one ordered triad with equal prior probabilities for the two signs. The first two spins supply a plane, but each pair taken separately has identical Gram data under the two hypotheses and hence identical twirled states. Can the signed volume extract all the information accessible to a joint measurement?

Set \(\hbar=1\), \(s=\pm1\), \(b=1/\sqrt2\), \(u=(b,b,0)\),
\(z=(0,0,1)\). The input \(\psi_{j,s}\) is the product of highest-weight
coherent states along \(x,y,u\cos(h/\sqrt j)+s z\sin(h/\sqrt j)\), with
\(x,y\) the first two Cartesian unit vectors. Write \(\rho_{j,s}\) for
its normalized common Haar twirl. The double cover makes no difference
on density operators. All limits take \(2j\) through positive integers
with \(h\) fixed.

Define \[
c=\frac{2+\sqrt2}{\sqrt{12}},\qquad
r=\frac{1-c}{1+c},\qquad a=\frac{h}{2\sqrt c},\qquad
\tau=(1-r)\sum_{n\ge0}r^n|n\rangle\langle n|.
\] For an oscillator with \([Q,P]=i\) and
\(D(\alpha)=\exp(\alpha d^\dagger-\bar\alpha d)\), \(d=(Q+iP)/\sqrt2\),
put \(\sigma_s=D(isa)\tau D(isa)^\dagger\). Then \[
\boxed{\lim_j P_{\rm opt}(j)=\frac12-\frac14\|\sigma_+-\sigma_-\|_1
<\Phi(-h)=\lim_j P_{\rm triple}(j).}
\] Here \(\Phi\) is the standard normal CDF. Section 5 gives a
convergent finite-matrix formula with a tail bound. The slight thermal
mixing is essential to the formula. The surviving position and momentum
involve different unit vectors in the three input modes.

\section{Exact variational problem and local
embedding}\label{exact-variational-problem-and-local-embedding}

Let \(D_j=\|\rho_{j,+}-\rho_{j,-}\|_1/2\). By the positive spectral
projection of the difference, \[
D_j=\max_{0\le E_j\le I,\ [E_j,U_j(g)]=0}
\big(\langle E_j\rangle_{\psi_{j,+}}-\langle E_j\rangle_{\psi_{j,-}}\big),
\qquad P_{\rm opt}(j)=(1-D_j)/2 .
\] Indeed the difference is invariant and invariant effects have
unchanged expectations under twirling. \(U_j\) denotes the collective
representation. This equality allows a proof using the original vectors
throughout.

In fact total spin alone gives error $1/2$ for every $j$. Time reversal followed by a half-turn around $z$ maps each spin direction to its reflection through the base plane. This antiunitary interchanges the inputs up to phase and fixes each spectral projection of total angular momentum squared. Real projection probabilities are therefore unchanged.

For the three \textbf{base} axes \(n_i=x,y,u\), choose right-handed
local frames \((t_i,z,n_i)\) with \(t_i=z\times n_i\). Embed each
magnetic level \(m=j-k\) into oscillator number \(k\), \(0\le k\le 2j\),
with the usual positive ladder coefficients. Extend operators by zero
outside the product cutoff. On the common finite-number span, \[
J_{i,n_i}=j-N_i,\qquad
J_{i,t_i}/\sqrt j\longrightarrow q_i,\qquad J_{i,z}/\sqrt j\longrightarrow p_i ,
\] where \([q_i,p_l]=i\delta_{il}\) and vacuum variances are \(1/2\).
The longitudinal identity holds inside the cutoff. The raising
coefficient divided by \(\sqrt{2j}\) is \(\sqrt{k(1-(k-1)/(2j))}\),
proving the limits and convergence of any fixed product of these scaled
transverse components and number operators on this span.

For clarity, whenever self-adjoint \(A_j\) converge there to a real
linear field \(A\), the span is a core by the analytic-vector criterion
(iterating a field grows at most as \(C^m\sqrt{(k+m)!/k!}\) on a fixed
level \(k\)). The resolvent identity on vectors \((A\pm i)f\) from the
core and the unit resolvent bound give strong resolvent convergence.
Thus \(e^{itA_j}\to e^{itA}\) strongly for each fixed \(t\) by
self-adjoint functional calculus. Outside the cutoff exponentials act as
the identity. In particular rotating the third base spin by
\(-s h/\sqrt j\) around \(t_3\) gives, up to phase, \[
\psi_{j,s}\to \psi_s=e^{ishq_3}|000\rangle
\] in norm. The momentum shift is \(s h\). No unknown orientation is
estimated.

\section{Converse for every invariant
test}\label{converse-for-every-invariant-test}

Take a subsequence attaining the upper limit of \(D_j\) and a further
weak-operator convergent subsequence of maximizing effects, with limit
\(0\le E\le I\) (bounded ball on a separable space). Norm convergence of
the two vectors gives convergence of the objective. For any fixed real
vector \(w\), the generator \[
A_j(w)=w\cdot\sum_i(\mathbf J_i-j n_i)/\sqrt j
\] inside the cutoff generates a common rotation up to phase. Its
limiting field is \(\sum_i(w\cdot t_i)q_i+w_z\sum_i p_i\). Since both
unitaries and adjoints converge strongly, commutation passes to \(E\) by
testing matrix elements. Taking \(w=u, z\times u,z\) shows that \(E\)
commutes with all exponentials of \[
q_f,\quad q_g,\quad p_l,\qquad
f=(b,-b,0),\quad g=(b,b,1),\quad l=(1,1,1),
\] where subscripts denote real linear combinations in mode space.

Split off the orthogonal mode \(f\). Both states are vacuum on it, since
\(f_3=0\). Compress \(E\) in that vacuum. This leaves an effect with the
same objective on the two symmetric modes, commuting with the Weyl
groups of \(q_g,p_l\). In this plane set \[
v=(-1,-1,2)/\sqrt6,\qquad w_0=(-b,-b,1)/\sqrt2 .
\] Then \(v\cdot l=w_0\cdot g=0\), \(v\cdot w_0=c\),
\(g\cdot l=1+\sqrt2\). The two canonical pairs \[
(q_g,p_l/(g\cdot l)),\qquad (Q,P)=(q_v,p_{w_0})/\sqrt c
\] commute across pairs. For example, take the position change with rows
\(g,v/\sqrt c\) in orthonormal plane coordinates and the inverse
transpose on momenta. The Jacobian-corrected change of variables
realizes it unitarily. By irreducibility of translations and
multiplications on the first coordinate the compressed effect is
\(I\otimes F\) for an arbitrary allowed effect \(F\) on the second.

On this second coordinate the input characteristic function is \[
\langle e^{i(tQ+kP)}\rangle_s
=\exp\left[-(t^2+k^2)/(4c)+i k s h/\sqrt{2c}\right].
\] It follows directly from vacuum Weyl expectations. This is
\(\sigma_s\) above, since \((1+r)/(1-r)=1/c\) (equivalently sum the
number-state characteristic functions using the Laguerre generating
function). Hence \(\limsup D_j\le\|\sigma_+-\sigma_-\|_1/2\). The
compression disposes of possible side information from the commuting
mode even for tests varying with \(j\).

\section{Attainment with exact spin
invariants}\label{attainment-with-exact-spin-invariants}

Consider the two self-adjoint scalars \[
B_j=\frac{\mathbf J_2\cdot\mathbf J_3-\mathbf J_1\cdot\mathbf J_3}{\sqrt{3c}\,j^{3/2}},
\quad
T_j=\frac{\mathbf J_1\cdot(\mathbf J_2\times\mathbf J_3)}{j^{5/2}},
\qquad C_j=T_j/\sqrt{2c}.
\] The dot difference has first variation \(b(-q_1-q_2+2q_3)\) after
division by \(j^{3/2}\). The determinant has zero base value and only
out-of-plane first variation \(-b p_1-b p_2+p_3\) after division by
\(j^{5/2}\). All other terms on a fixed finite-number vector are
\(O(j^{-1/2})\) by the ladder estimates. Thus \(B_j,C_j\) converge on
the core to \(Q,P\) respectively, and their exponential groups converge
strongly. These scalars use only labels and contractions.

Here is the step from fields to effects. In the limiting representation
the unitaries of \(Q,P\) generate the full bounded-operator algebra of
the second coordinate tensored with identities. For any target effect
\(F\) there, Kaplansky density applied to \(2F-I\) gives self-adjoint
contractions from the generated unital C*-algebra approximating it
strongly. Approximate one such contraction in norm by a self-adjoint
finite sum of words in the unitaries. Replace each letter by its
finite-spin counterpart. For each fixed word sum the result \(H_j\)
converges strongly to the chosen sum \(H\) and is uniformly bounded by
the absolute coefficient sum. Apply the continuous function \[
L(x)=\max(0,\min(1,(x+1)/2)).
\] Polynomial approximation on that bounded interval gives
\(L(H_j)\to L(H)\) strongly. Restrict to the spin cutoff, which reduces
every word. These are genuine invariant effects. The two limiting
expectations approximate those of \(F\) arbitrarily closely by first
choosing the strong approximation on the two vectors and then the norm
approximation (continuous functional calculus). Hold those choices fixed
while taking \(j\to\infty\), then let the tolerance vanish. Taking the
Helstrom effect gives the matching lower limit for \(D_j\).

This proves convergence of the actual trace distances without asserting
norm convergence of the individually twirled states in the local
embedding. Products of unitaries specify a single joint effect, with no
extra preparations or simultaneous sharp measurement of incompatible
fields.

\section{Triple product and strict
gap}\label{triple-product-and-strict-gap}

\(T_j\) converges in distribution under each hypothesis to
\(\sqrt{2c}P\sim N(s h,1)\) by the strong exponential limit. Threshold
zero with any tie rule therefore has error tending to \(\Phi(-h)\). As a
normalization check, the exact mean is \(s\sqrt j\sin(h/\sqrt j)\).

Weak convergence alone would leave open a finer test on the discrete
spectrum. For any effect obtained by classical processing of that
spectrum, the effect also commutes with \(e^{it C_j}\) for every \(t\).
Repeat the subsequence argument of Section 2. Compression preserves this
additional commutation because \(P\) acts only in the symmetric plane.
Thus \(F\) commutes with the momentum group and is a multiplication
effect in momentum space, whose spectrum has multiplicity one on the
retained mode. The two normal densities have their unique crossing at
zero. Their best classical error is \(\Phi(-h)\), proving the full
spectral claim. The same converse even allows invariant effects
commuting with \(T_j\).

For precision, maximize over invariant effects commuting with $T_j$ at each $j$. Every subsequential upper limit of their bias is bounded by the momentum optimum above, and the threshold belongs even to the smaller spectral class. This sandwiches the two optimal errors, including arbitrary randomization within the spectral decision rule.

To prove strictness let \(\Delta=\sigma_+-\sigma_-\), \(m=h/\sqrt{2c}\)
and let \(S\) project onto positive momentum. The momentum kernels, by
Fourier inversion of the displayed characteristic function, are \[
\sigma_s(p,p')=\sqrt{c/\pi}\,
\exp\left[-c((p+p')/2-sm)^2-(p-p')^2/(4c)\right].
\] On \(p>0>p'\) the difference is nonzero except on \(p+p'=0\). Hence
\(S\Delta(I-S)\ne0\). Every maximizing effect for
\(\mathrm{Tr}(F\Delta)\) acts as identity on the positive support and
zero on the negative support, by equality in the positive/negative part
bound. It must commute with \(\Delta\). Thus the optimal momentum rule
\(S\) is strictly suboptimal among all effects for each \(h>0\). At
\(h=0\) both errors are \(1/2\). No uniform positive gap as \(h\) varies
is claimed.

A quantitative witness uses only two wave packets. Take normalized indicators $e_+,e_-$ of $[2,3]$ and $[-1,0]$ in momentum space. Write $A,D$ for their diagonal entries of $\Delta$ and $B$ for the cross entry. The kernel above gives $B>0$ since the sum of the momenta is positive throughout the rectangle. Replace the projection onto $e_+$ in $S$ by the top eigenprojection of the two-dimensional compression, leaving the orthogonal complement of this plane unchanged. The gain in bias is the top eigenvalue minus $A$, giving
\[
 \Phi(-h)-P_{\rm opt}(\infty)\ \ge\
 \frac{\sqrt{(A-D)^2+4B^2}-(A-D)}4>0\qquad(h>0).
\]
All entries are integrals over fixed unit rectangles. This witness need not be the optimal effect.

\section{Numerical evaluation of the limiting
formula}\label{independent-evaluation-of-the-limiting-formula}

Rotate the oscillator phase so the displacements are real \(\pm a\). Let
\(M\) denote the plus state in that convention. Its number entries are
\[
M_{kl}=(1-r)e^{-(1-r)a^2}\sqrt{k!l!}
\sum_{t=0}^{\min(k,l)}
\frac{r^t[(1-r)a]^{k+l-2t}}{t!(k-t)!(l-t)!}.
\] Indeed the generating kernel \(\sum M_{kl}x^ky^l/\sqrt{k!l!}\) is
\((1-r)\exp[-(1-r)a^2+(1-r)a(x+y)+rxy]\), obtained by applying the
normal-ordered displacement to the kernel \((1-r)e^{rxy}\). The minus
state has the factor \((-1)^{k+l}\). Let \(K_N\) be the even-row,
odd-column block of \(M\) for indices below \(N\). The compressed
difference has off-diagonal blocks \(2K_N,2K_N^\dagger\), so with the
trace norm (sum of singular values) \[
p_N=\tfrac12-\|K_N\|_1,\qquad
0\le p_N-P_{\rm opt}(\infty)\le \sqrt{\epsilon_N},
\quad \epsilon_N=1-\sum_{k<N}M_{kk}.
\] Compression contracts trace norm. For each state the discarded
difference has trace norm at most \(2\sqrt{\epsilon_N}\) by projecting a
purification and using the triangle inequality on the two rank-one
terms. The tails coincide by parity and vanish by normalization. This
bound uses exact entries. For a cancellation-free tail estimate use
\(\epsilon_N\le t^{-N}(1-r)/(1-rt)\exp[(1-r)a^2(t-1)/(1-rt)]\) for
\(1<t<1/r\), by summing the diagonal generating series and using
Markov's inequality.

The table uses $N=24$ and $t=10$ in the tail estimate. The supplement evaluates the upper bound directly to avoid subtraction near one. Floating-point roundoff is outside this truncation estimate.

\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(h\) & Optimal limit, approximate & Triple-product limit,
approximate \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0.5 & 0.266397 & 0.308538 \\
1 & 0.104503 & 0.158655 \\
2 & 0.005183 & 0.022750 \\
\end{longtable}

\section{Related work and scope}\label{related-work-and-scope}

\begin{itemize}
\item
  M. Gu\c{t}\u{a} and J. Kahn, \href{https://arxiv.org/abs/quant-ph/0512075}{\emph{Local asymptotic normality for qubit states}}, connect local qubit models to oscillator shifts. Our issue is which effects survive a common rotation constraint and which remain after imposing commutation with the exact finite-spin volume. We derive both restrictions directly.
\item
  \href{https://arxiv.org/pdf/quant-ph/0610030}{Bartlett, Rudolph and
  Spekkens, \emph{Reference frames, superselection rules, and quantum
  information}}, Sec. II.C and Eq. (3.22), give the collective twirl and
  the survival of multiplicity spaces. Here the finite invariant
  optimization retains those spaces. Keeping total spin alone would
  discard available measurements.
\item
  \href{https://doi.org/10.1103/PhysRevA.72.022304}{Collins et al.,
  \emph{Quantum gloves}, Phys. Rev.~A \textbf{72}, 022304 (2005)},
  especially Sec. II and the orbital constructions, address spatial
  handedness with parity-sensitive resources. Spin is axial. Under an
  improper orthogonal transformation \(R\), all spins transform by the
  proper matrix \((\det R)R\). Their ordered scalar triple product is
  parity even. Whenever the sine of the tilt is nonzero (eventually for fixed positive $h$), the two signs label distinct proper-rotation orbits
  of spin configurations and do not communicate spatial parity.
\item
  \href{https://arxiv.org/abs/quant-ph/0310009}{Bartlett, Rudolph and
  Spekkens, \emph{Optimal measurements for relative quantum
  information}} study relative parameters of a pair of spins. All three
  pairwise direction cosines here agree between the hypotheses. The
  noncommuting joint algebra still matters.
\item
  \href{https://arxiv.org/abs/2306.14804}{\emph{Quantum circuits to
  measure scalar spin chirality}} concerns measurement of the scalar
  observable. Estimation of its expectation and optimal binary
  discrimination of this twirled pair are different objectives.
\item
  \href{https://doi.org/10.1103/PhysRevA.84.012306}{David Jennings,
  \emph{Optimal primitive reference frames}, Phys. Rev.~A \textbf{84},
  012306 (2011)}, Appendix C, describes access to a protected virtual
  qubit of three spin-1/2 systems via rotationally invariant
  observables. That work motivates examining the algebra rather than a
  single contraction; its task is preservation of quantum information,
  not optimal discrimination in the near-coplanar large-spin limit
  studied here.
\end{itemize}

The limits hold for each fixed finite \(h>0\). They do not establish
rates at finite \(j\), uniformity as \(h\) varies, or a practical
detector implementation. The matrix evaluations illustrate the limiting
formula; the strict comparison and asymptotic optimality use no
numerical assumptions. The direction labels do not constitute a shared
reference frame.

\section*{Declarations}
Funding: None. Conflicts of interest: None.

Data availability: No experimental data were used. The supplementary Python program reproduces the numerical table.

AI assistance: The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work. OpenAI Codex assisted with proof checking, drafting the quantitative bound, revising the text and preparing the numerical checks.
\end{document}